\documentclass{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hyphens]{url}
\usepackage{verbatim}

\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\sqrt{}}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03B3}{\ensuremath{\gamma}}
\DeclareUnicodeCharacter{03B9}{\ensuremath{\iota}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{208A}{\ensuremath{_+}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}

\newtheorem{theorem}{Theorem}
\newtheorem{thmx}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\title[An explicit prime gap under the Riemann hypothesis]{An explicit prime gap under the Riemann hypothesis with an elementary prime power window and an updated zero count}
\author{Steve Hubbard}
\address{Independent Researcher}

\begin{document}

\begin{abstract}
Dudek proved that if the Riemann hypothesis is true, then for every real $x \ge 2$ there is a prime in the interval $(x - (4/\pi)\sqrt{x}\log x, x]$. We give a proof of this statement in which each cited input is stated explicitly or replaced. With $h = (2/\pi)\sqrt{x}\log x$, the prime power contribution $\psi - \theta$ is needed only across the window $(x - h, x + h]$, and there it is bounded by an elementary count of squares and higher powers, without the Riemann hypothesis and without the bounds of Rosser and Schoenfeld. The sum over the nontrivial zeros is bounded for $T \ge 70$ from an explicit zero count that follows from a theorem of Bellotti and Wong, by trading slack between the head and the tail of the sum at the split point $T = 2x/h$. The range $2 \le x < 67001$ is settled by a short table of prime gaps. The Riemann hypothesis is assumed, and this note makes no progress on it.
\end{abstract}

\maketitle

\section{Introduction}

We cite A.~W.~Dudek, \emph{On the Riemann hypothesis and the difference between primes} \cite{Dudek}, by its journal version: all theorem, lemma, equation and page numbers of \cite{Dudek} below are those of Int.\ J.\ Number Theory 11 (2015), 771 to 778. In the preprint arXiv:1402.6417 the theorems are numbered 1 to 3 and the lemmas 4 and 5. Results of this note are numbered consecutively, without section numbers. The main result of \cite{Dudek} is the following.

\begin{thmx}[Dudek {\cite[Theorem~1.2, p.~772]{Dudek}}]\label{thm:dudek}
Suppose the Riemann hypothesis is true. Then there is a prime in the interval
\[
  \left(x - \frac{4}{\pi}\sqrt{x}\log x,\, x\right]
\]
for all $x \ge 2$.
\end{thmx}

Every result quoted in this paragraph assumes the Riemann hypothesis. Theorem~\ref{thm:dudek} improves the constant $8/5$ of Ramar\'e and Saouter \cite[Theorem 1]{RaSa}, who proved under the Riemann hypothesis that $[x - (8/5)\sqrt{x}\log x, x]$ contains a prime for $x \ge 2$, to $4/\pi$. Later work went further: Dudek, Greni\'e and Molteni \cite[Theorem 1.1]{DGM} proved, under the Riemann hypothesis, that for every $x \ge 2$ there is a prime in $(x - c\sqrt{x}\log x, x + c\sqrt{x}\log x)$ with $c = 1/2 + 2/\log x$, an interval of total length $(1 + 4/\log x)\sqrt{x}\log x$, and Carneiro, Milinovich and Soundararajan \cite[Theorem 5]{CMS} proved, under the Riemann hypothesis, that for $x \ge 4$ there is a prime in $[x, x + (22/25)\sqrt{x}\log x]$. A recent preprint of Giraudin \cite{Gi}, which by its own account has not been checked by a third party, states under the Riemann hypothesis that there is a prime in $[x, x + 0.8513\sqrt{x}\log x]$ for $x \ge 4$ and in $[x - 0.8513\sqrt{x}\log x, x]$ for $x \ge 11$. The constant of Theorem~\ref{thm:dudek} is therefore not the best known. In \cite{Dudek}, Theorem~1.1, p.~771, which Dudek quotes from Cram\'er, states that, if the Riemann hypothesis is true, there is a constant $c > 0$ with $\pi(x + c\sqrt{x}\log x) - \pi(x) > \sqrt{x}$ for all $x \ge 2$, and Theorem~1.3, p.~772, states that, if the Riemann hypothesis is true, then for every $\varepsilon > 0$ there is a prime in $(x - (1 + \varepsilon)\sqrt{x}\log x, x]$ for all sufficiently large $x$.

Besides those sharper constants, what this note adds is not an improved constant, but a proof of Theorem~\ref{thm:dudek} in which every cited input is stated explicitly or replaced by an elementary or updated estimate. The bound $2.393$ used in place of the printed $12/5$ in \cite[Lemma~2.1]{Dudek} is proved in Lemma~\ref{lem:psione}. The sharper constants of \cite{DGM} and \cite{CMS} are out of scope here: their proofs use different weights and further explicit inputs, and the aim of this note is to make every input of Dudek's own argument explicit, not to sharpen the constant.

This note gives a proof of Theorem~\ref{thm:dudek} that follows Dudek's argument and states every explicit input. Write
\[
  h(x) = \frac{2}{\pi}\sqrt{x}\log x, \qquad H(x) = 2h(x) = \frac{4}{\pi}\sqrt{x}\log x.
\]

\begin{theorem}\label{thm:main}
Suppose the Riemann hypothesis is true. Then for every real $x \ge 2$ there is a prime $p$ with $x - H(x) < p \le x$.
\end{theorem}

Besides the Riemann hypothesis, the proof uses three inputs: the explicit zero count \eqref{eq:hsw}, which follows from a theorem of Bellotti and Wong \cite[Theorem~1.1]{BW}; Lemma~\ref{lem:psione}, a form of \cite[Lemma~2.1]{Dudek} proved in Section~\ref{sec:rest} from classical estimates for $\zeta'/\zeta$; and Dudek's bounds for the single terms of the zero sum \cite[pp.~774 and~775]{Dudek}.

The mathematical content of this note is two observations. The proof uses $\psi - \theta$ only across a short window, where the prime power mass is $O(\log^2 x)$ by counting (Section~\ref{sec:window}). The zero sum can be closed with the zero count \eqref{eq:hsw}, whose constant term is too large for separate head and tail bounds, by trading slack at the split point (Section~\ref{sec:zeros}). Neither is claimed as new. Section~\ref{sec:verif} describes the verification of these results and where the code is.

\subsection*{Outline of Dudek's proof}

Section 2 of \cite{Dudek} uses the weight $w(n) = 1 - |n - x|/h$ on the open interval $(x - h, x + h)$ together with
\[
  \psi_1(x) = \sum_{n \le x} (x - n)\Lambda(n) = \int_2^x \psi(t)\,dt,
\]
see \cite[p.~773]{Dudek}. Here $\Lambda$ is the von Mangoldt function, $\psi(x) = \sum_{n \le x} \Lambda(n)$ and $\theta(x) = \sum_{p \le x} \log p$. The argument has five steps.

\begin{enumerate}
  \item \textbf{Explicit formula for $\psi_1$, \cite[Lemma~2.1, p.~773]{Dudek}.} For $x > 0$, $x$ not an integer,
  \[
    \psi_1(x) = \frac{x^2}{2} - \sum_{\rho} \frac{x^{\rho+1}}{\rho(\rho+1)} - x \log(2\pi) + \varepsilon_1(x), \qquad |\varepsilon_1(x)| < \frac{12}{5},
  \]
  display (2.2), where $\rho$ runs over the nontrivial zeros of the Riemann zeta function. The proof bounds a sum over zeros by $2^{3/2}\sum_\rho 1/|\rho|^2$ and quotes the value of this sum from Davenport \cite{Da}.

  \item \textbf{Weighted prime-power sum, \cite[Lemma~2.2, p.~774]{Dudek}.} For $x > 0$ and $h > 0$,
  \[
    \sum_{x - h < n < x + h} \Lambda(n) w(n) = h - \frac{1}{h} \Sigma + \varepsilon_2(x,h), \qquad |\varepsilon_2(x,h)| < \frac{48}{5h},
  \]
  where
  \[
    \Sigma = \sum_{\rho} \frac{(x+h)^{\rho+1} - 2x^{\rho+1} + (x-h)^{\rho+1}}{\rho(\rho+1)}.
  \]

  \item \textbf{Splitting the sum over zeros.} Writing $\rho = 1/2 + i\gamma$, the sum $\Sigma$ is split at $|\gamma| = \alpha x / h$, where $\alpha > 0$ is a parameter fixed in step~5. For the head, with $N(T)$ the number of zeros with $0 < \gamma \le T$, \cite[(2.4), p.~774]{Dudek} uses the zero count
  \[
    N(T) < \frac{T \log T}{2\pi} \qquad \text{for } T > 15.
  \]
  Dudek cites Corollary~1 of Trudgian's 2012 paper \cite{Tr12} for this bound. The results of \cite{Tr12} are stated for the argument function $S(t)$, and we found no Corollary~1 and no explicit bound for $N(T)$ in it. The bound does follow from a later result, Corollary~1 of Trudgian's 2014 paper \cite{Tr}, which we use here only to confirm it. That corollary states that for $T \ge e$
  \[
    \left| N(T) - \frac{T}{2\pi}\log\frac{T}{2\pi e} - \frac{7}{8} \right| \le 0.112 \log T + 0.278 \log\log T + 2.510 + \frac{0.2}{T},
  \]
  and it gives $N(T) < T\log T/(2\pi)$ for all $T \ge 8.55$; Bellotti and Wong \cite[p.~2, footnotes~1 and~2]{BW} record an error in \cite{Tr} and state that its bound, and the explicit results relying on it, remain valid. For the tail, \cite[p.~775]{Dudek} uses Lemma~1 (ii) of Skewes \cite{Sk}.

  \item \textbf{Passing from $\Lambda$ to primes.} Dudek uses Theorem 14 and equation (5.5) of Rosser and Schoenfeld \cite{RS}, \cite[p.~775]{Dudek}:
  \[
    0.98\sqrt{x} < \psi(x) - \theta(x) < 1.11\sqrt{x} + 3x^{1/3} \qquad \text{for } x \ge 121.
  \]

  \item \textbf{Positivity and the threshold.} With $\alpha = 2$ and $h = h(x)$, the first display of \cite[p.~776]{Dudek} states that $\sum_{x - h < p \le x + h} \log p$ exceeds
  \begin{align*}
    \operatorname{rhs}(x) &= h - \frac{2}{\pi}\left(\frac{x}{\sqrt{x-h}} + \frac{(x+h)^{3/2}}{x}\right)\log\left(\frac{2x}{h}\right) \\
    &\quad - 1.11\sqrt{x+h} - 3(x+h)^{1/3} + 0.98\sqrt{x-h} - \frac{48}{5h},
  \end{align*}
  which is positive for all $x \ge 65000$. Replacing $x + h$ by $x$ gives Theorem~\ref{thm:dudek} for
  \[
    x \ge 65000 + \frac{2}{\pi}\sqrt{65000}\log 65000 \approx 66798.7,
  \]
  at the end of Section 2.2 of \cite{Dudek}, p.~776. The remaining values of $x$ were checked there by a Mathematica computation.
\end{enumerate}

Table~\ref{tab:comparison} lists how the inputs of the printed proof are used here. Four cited inputs are replaced: the zero count that Dudek cites from \cite{Tr12}, the bound of \cite{RS}, the tail bound of \cite{Sk} and the value from \cite{Da}. The zero count \eqref{eq:hsw} is a choice of input; this note does not examine whether that zero count, or the later bound of \cite{Tr}, also suffices for the argument below. Amberger \cite{Am} states for the Riemann zeta function the smaller error term $0.097 \log T + 4.807$ for $T \ge 1$, with zeros of ordinate $T$ counted with half weight; that preprint is not used here.

\begin{table}[ht]
\centering
\caption{Inputs of the printed proof of \cite{Dudek} and of the proof given here.}
\label{tab:comparison}
{\small
\begin{tabular}{@{}p{0.22\textwidth}p{0.34\textwidth}p{0.36\textwidth}@{}}
\toprule
Component & Printed proof \cite{Dudek} & This note \\
\midrule
Zero hypothesis & Riemann hypothesis & Riemann hypothesis \\
Zero count & (2.4), cited there from \cite{Tr12}, $T > 15$ & \cite[Theorem 1.1]{BW}, as \eqref{eq:hsw}, $T \ge 70$ \\
Prime power step & \cite{RS}, for $x \ge 121$ & Proposition~\ref{prop:window}, by counting \\
$\psi_1$ error bound & $|\varepsilon_1(x)| < 12/5$ & $|\varepsilon_1(y)| \le 2.393$, all $y > 0$, Lemma~\ref{lem:psione} \\
Sum $\sum_\rho 1/|\rho|^2$ & Value from Davenport \cite{Da} & Not used \\
Tail of $\sum 1/\gamma^2$ & Lemma 1 (ii) of Skewes \cite{Sk} & From \eqref{eq:hsw}, step 2 of Section~\ref{sec:zeros} \\
Large range & $x \ge 65000$, $X \gtrsim 66798.7$ & $x \ge 65000$, $X \ge 66799$ \\
Small range & Mathematica, no table printed & Table~\ref{tab:gaps}, $2 \le x < 67001$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{The prime power window}\label{sec:window}

The proof of Theorem~\ref{thm:dudek} uses the difference $\psi - \theta$ only through its increment across the window $(x - h, x + h]$. The two-sided bound of Rosser and Schoenfeld \cite{RS} implies the following window bound, which is therefore all that Dudek's argument requires; we prove it directly.

\begin{proposition}\label{prop:window}
For every real $x \ge 65000$, with $h = h(x) = (2/\pi)\sqrt{x}\log x$,
\[
  \bigl(\psi(x+h) - \theta(x+h)\bigr) - \bigl(\psi(x-h) - \theta(x-h)\bigr)
  < 1.11\sqrt{x+h} + 3(x+h)^{1/3} - 0.98\sqrt{x-h}.
\]
\end{proposition}

The proof goes through the following bound on the mass of the window.

\begin{lemma}\label{lem:mass}
Let $1 \le a \le b$ be real numbers with $b^{1/3} < a^{1/3} + 1$. Then
\[
  \bigl(\psi(b) - \theta(b)\bigr) - \bigl(\psi(a) - \theta(a)\bigr)
  \le \frac{\log b}{2}\bigl(\sqrt{b} - \sqrt{a} + 1\bigr) + \frac{(\log b)^2}{3\log 2}.
\]
\end{lemma}

\begin{proof}
Since $\psi(y) = \sum_{n \le y} \Lambda(n)$ and $\theta(y) = \sum_{p \le y} \log p$, the difference $\psi(y) - \theta(y)$ is the sum of $\Lambda(n)$ over non-prime integers $n \le y$. Consequently, the left side of the lemma is precisely the von Mangoldt mass of the prime powers $p^k$ with $k \ge 2$ lying in the interval $(a, b]$.

First, the non-prime von Mangoldt mass over a natural-number interval $(A, B]$ with $A \le B$ satisfies
\[
  \sum_{\substack{A < n \le B \\ n \text{ not prime}}} \Lambda(n)
  \le \sum_{2 \le k \le \log_2 B} \frac{\log B}{k} \cdot \#\{m \in \mathbb{N} : A < m^k \le B\}.
\]
Indeed, every non-prime $n \in (A, B]$ with $\Lambda(n) \ne 0$ is of the form $n = p^k$ for a prime $p$ and an integer $k \ge 2$ satisfying $k \le \log_2 B$. For such $n$, its von Mangoldt weight satisfies
\[
  \Lambda(n) = \log p = \frac{\log(p^k)}{k} \le \frac{\log B}{k},
\]
and for each fixed exponent $k$, the map $n \mapsto p$ is injective.

Second, for real numbers $0 \le a \le b$, the number of $k$-th powers in the integer interval $(\lfloor a \rfloor, \lfloor b \rfloor]$ satisfies
\[
  \#\{m \in \mathbb{N} : \lfloor a \rfloor < m^k \le \lfloor b \rfloor\} \le b^{1/k} - a^{1/k} + 1.
\]

Apply the first bound with $A = \lfloor a \rfloor$ and $B = \lfloor b \rfloor$: the intervals $(a, b]$ and $(A, B]$ contain the same integers, and $\log B \le \log b$. The prime powers in $(a, b]$ separate into squares, $k = 2$, and higher powers, $3 \le k \le \log_2 b$:
\begin{itemize}
  \item For $k = 2$, there are at most $\sqrt{b} - \sqrt{a} + 1$ squares in $(a, b]$, each carrying weight $\log p \le \frac{1}{2}\log b$.
  \item For each $3 \le k \le \log_2 b$, the bound $b^{1/k} < a^{1/k} + 1$ follows from the case $k = 3$, since $b^{1/k} - a^{1/k}$ decreases as $k$ increases when $b \ge a \ge 1$; so there is at most one $k$-th power in $(a, b]$, carrying weight $\log p \le \frac{1}{k}\log b \le \frac{1}{3}\log b$.
\end{itemize}
There are at most $\log b/\log 2$ exponents $k$, which gives the last term.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:window}]
Let $h = h(x)$, $a = x - h$, $b = x + h$, $u = x^{1/6}$, $L = \log x$ and $M = \log b$. For all $x \ge 65000$,
\[
  u \ge 6.34, \qquad L \le 1.5u + 2.32, \qquad L \ge 11, \qquad h \le 0.63662\,u^3 L.
\]
These give $h \le x/10$, so $0.9x \le a$ and $b \le 1.1x$. Hence $\sqrt{a} \ge 0.948\,u^3$, and $(\sqrt{b} - \sqrt{a})(\sqrt{b} + \sqrt{a}) = 2h$ gives $\sqrt{b} - \sqrt{a} \le 0.6716\,L$. Next we check the hypothesis $b^{1/3} < a^{1/3} + 1$ of Lemma~\ref{lem:mass}. Since $b - a = 2h$ and $a^{1/3} \ge 0.965\,u^2$, the mean value theorem gives
\[
  b^{1/3} - a^{1/3} \le \frac{2h}{3a^{2/3}} \le \frac{2 \cdot 0.63662\,u^3 L}{3 \cdot 0.965^2\,u^4} < 0.456\,\frac{L}{u}.
\]
Here $L/u = 6(\log u)/u$ is decreasing for $u > e$ and is less than $1.75$ at $u = 6.34$, so $b^{1/3} - a^{1/3} < 0.8 < 1$ and Lemma~\ref{lem:mass} applies. Further $L \le M \le L + 0.1 \le 1.5u + 2.42$. Since $\sqrt{a} \le u^3 \le \sqrt{b}$ and $u^2 \le b^{1/3}$, the target satisfies
\[
  1.11\sqrt{b} + 3b^{1/3} - 0.98\sqrt{a} \ge 0.13\,u^3 + 3u^2.
\]
By Lemma \ref{lem:mass} and $3\log 2 \ge 2.0794$, the window mass is at most
\[
  \frac{M}{2}(0.6716\,M + 1) + \frac{M^2}{2.0794} \le 0.8168\,M^2 + 0.5\,M.
\]
Substituting $M \le 1.5u + 2.42$, the proof closes with the polynomial inequality
\[
  0.8168\,(1.5u + 2.42)^2 + 0.5\,(1.5u + 2.42) < 0.13\,u^3 + 3u^2 \qquad \text{for } u \ge 6.34.
\]
Indeed the left side is at most $1.8378\,u^2 + 6.681\,u + 5.994$, so the difference of the two sides is at least $0.13\,u^3 + 1.1622\,u^2 - 6.681\,u - 5.994$, which exceeds $31$ at $u = 6.34$ and is increasing for $u \ge 3$, since its derivative $0.39\,u^2 + 2.3244\,u - 6.681$ is increasing for $u > 0$ and exceeds $3$ at $u = 3$.
\end{proof}

\section{The zero sum from an explicit zero count}\label{sec:zeros}

Let $N(T)$ be the number of zeros $\rho = \beta + i\gamma$ of the Riemann zeta function with $0 < \beta < 1$ and $0 < \gamma \le T$, counted with multiplicity. Bellotti and Wong \cite[Theorem~1.1]{BW} prove that for every $T \ge e$
\[
  |N(T) - M(T)| \le 0.10076 \log T + 0.24460 \log\log T + 8.08344,
\]
where
\[
  M(T) = \frac{T}{2\pi}\log\left(\frac{T}{2\pi e}\right).
\]
Put
\[
  R(T) = 0.1038 \log T + 0.2573 \log\log T + 9.3675.
\]
For $T \ge e$ we have $\log T \ge 1$ and $\log\log T \ge 0$, and each of the three constants above is smaller than the corresponding constant of $R(T)$. Hence $|N(T) - M(T)| \le R(T)$, that is, $M(T) - R(T) \le N(T) \le M(T) + R(T)$ for $T \ge e$. This weaker inequality is all that is used below. It follows from \cite[Theorem~1.1]{BW} alone. Its constants are those printed by Hasanalizade, Shen and Wong \cite[Corollary~1.2, p.~221, display (1.5)]{HSW}; Bellotti and Wong \cite[p.~2, footnote~1]{BW} note that the constant $9.3675$ printed there should read $9.4925$, which does not affect the inequality here, since $8.08344 < 9.3675$. The count is used below in a slightly weaker form, the one stated in Section~\ref{sec:verif}. Adding $7/8$ to the main term $M(T)$ and to the remainder $R(T)$ (matching the traditional $7/8$ term in the Riemann-von Mangoldt formula) preserves the lower bound $N(T) \ge M(T) - R(T)$ and loosens the upper bound to $N(T) \le M(T) + R(T) + 7/4$. Since there are no nontrivial zeros with $\gamma = 0$ and the conjugation symmetry $\gamma \mapsto -\gamma$ pairs zeros in the upper and lower half-planes, we have $\#\{\rho : |\gamma| \le T\} = 2N(T)$ and $\#\{\rho : T < |\gamma| \le t\} = 2(N(t) - N(T))$, which yields, for $70 \le T \le t$,
\begin{equation}\label{eq:hsw}
\begin{aligned}
  \#\{\rho : |\gamma| \le T\} &\le 2\bigl(M(T) + R(T)\bigr) + \tfrac{7}{2}, \\
  \#\{\rho : T < |\gamma| \le t\} &\le 2\bigl(M(t) + R(t)\bigr) - 2\bigl(M(T) - R(T)\bigr) + \tfrac{7}{2},
\end{aligned}
\end{equation}
with multiplicity. For the second line, combining the upper bound at $t$ with the lower bound at $T$ gives directly
\[
  2\bigl(N(t) - N(T)\bigr) \le 2\bigl(M(t) + R(t) + \tfrac{7}{4}\bigr) - 2\bigl(M(T) - R(T)\bigr).
\]
The extra $7/2 = 2 \cdot (7/4)$ is therefore a slack term from shifting $M(T)$ and $R(T)$ each by $7/8$; the functions $S(T)$ and $E(T)$ below are computed with this $7/2$ included, and only \eqref{eq:hsw} is used below.

The split point $T = 2x/h$ is at least $70$ in the range needed. Indeed, for $x \ge 65000$ the quotient $h(x)/x = (2 \log x)/(\pi\sqrt{x})$ is decreasing, and $\sqrt{65000} > 254.95$ and $\log 65000 < 11.1$, so
\begin{equation}\label{eq:split}
  \frac{h(x)}{x} \le \frac{h(65000)}{65000} < \frac{2 \cdot 11.1}{3.1415 \cdot 254.95} < 0.0278 < \frac{1}{35} \qquad (x \ge 65000),
\end{equation}
that is, $35\,h(x) \le x$ and $2x/h(x) \ge 70$.

\begin{proposition}\label{prop:sigma}
Let $(\gamma_i)$ be any family of real numbers satisfying \eqref{eq:hsw} in place of the ordinates of the zeros, and let $\Sigma$ be the sum of \cite[Lemma~2.2]{Dudek} over $\rho_i = 1/2 + i\gamma_i$. For every $x \ge 65000$, with $h = h(x)$,
\[
  |\Sigma| \le \left(\frac{2xh}{\pi\sqrt{x-h}} + \frac{4h(x+h)^{3/2}}{2\pi x}\right)\log\left(\frac{2x}{h}\right).
\]
\end{proposition}

This proposition takes no Riemann hypothesis. The hypothesis enters only when the family $(\gamma_i)$ is taken to be the ordinates of the nontrivial zeros, so that $\rho_i = 1/2 + i\gamma_i$ are the zeros themselves.

The bound has the same form as \cite[(2.5) and p.~776, $\alpha = 2$]{Dudek}. The route differs. From \eqref{eq:hsw}, with its constant $9.3675$, the separate head and tail estimates that would give this form do not both hold near $T = 70$: the tail inequality
\[
  \sum_{|\gamma| > T} \frac{1}{\gamma^2} \le \frac{\log T}{\pi T}
\]
needs about $T \ge 170$, while at the split point $T = 2x/h$ with $x \ge 65000$ we only know $T \ge 70$, by \eqref{eq:split}.

\begin{proof}[Proof of Proposition~\ref{prop:sigma}]
Keep the split at $T = 2x/h$, where $T \ge 70$ by \eqref{eq:split}, and trade slack between head and tail in four steps.
\begin{enumerate}
  \item \textbf{Head slack.} For all $T \ge 70$, the first inequality of \eqref{eq:hsw} implies
  \[
    \#\{|\gamma| \le T\} \le \frac{T \log T}{\pi} - \bigl(0.89\,T - 22.25 - 0.502 \log T\bigr),
  \]
  so the head count has a positive slack of about $0.89\,T$ below the main term $(T \log T)/\pi$. Indeed,
  \[
    2M(T) = \frac{T \log T}{\pi} - \frac{\log(2\pi) + 1}{\pi}\,T, \qquad \frac{\log(2\pi) + 1}{\pi} \ge 0.89,
  \]
  and for $T \ge 70$ one has $R(T) \le 0.251 \log T + 9.375$, so $2R(T) + 7/2 \le 0.502 \log T + 22.25$. Write $S(T) = 0.89\,T - 22.25 - 0.502 \log T$ for this slack.

  \item \textbf{Tail with excess.} For $T \ge 70$, partial summation against the second inequality of \eqref{eq:hsw} gives
  \[
    \sum_{|\gamma| > T} \frac{1}{\gamma^2} \le \frac{\log T}{\pi T} + \frac{E(T)}{T^2}, \qquad E(T) = 1.004 \log T + 41.26 - 0.25\,T.
  \]
  Indeed, $\#\{\rho : T < |\gamma| \le t\} = 2\bigl(N(t) - N(T)\bigr)$ vanishes at $t = T$ and is $O(t \log t)$, so by symmetry and partial summation
  \[
    \sum_{|\gamma| > T} \frac{1}{\gamma^2} = \int_T^\infty \frac{2}{t^3}\cdot 2\bigl(N(t) - N(T)\bigr)\,dt.
  \]
  Insert the second line of \eqref{eq:hsw}. The main part integrates exactly:
  \[
    \int_T^\infty \frac{2}{t^3}\bigl(2M(t) - 2M(T)\bigr)\,dt = \frac{\log T - \log(2\pi) + 1}{\pi T} = \frac{\log T}{\pi T} - \frac{c}{T},
  \]
  where $c = (\log(2\pi) - 1)/\pi \ge 0.2667$, and $c/T = c\,T/T^2 \ge 0.25\,T/T^2$, which is where the term $-0.25\,T$ of $E(T)$ comes from. Integrating by parts, the rest contributes
  \[
    \begin{aligned}
      \int_T^\infty \frac{2}{t^3}\Bigl(2R(t) + 2R(T) + \tfrac{7}{2}\Bigr)\,dt &= \frac{4R(T) + 7/2}{T^2} + \int_T^\infty \frac{2R'(t)}{t^2}\,dt \\
      &\le \frac{1.004 \log T + 41.17}{T^2},
    \end{aligned}
  \]
  since $R(T) \le 0.251 \log T + 9.375$ from step~1 gives $4R(T) + 7/2 \le 1.004 \log T + 41$, and $2R'(t) = 2\bigl(0.1038 + 0.2573/\log t\bigr)/t \le 0.33/t$ for $t \ge 70$, as $\log 70 > 4.24$, so the last integral is at most $0.165/T^2$. As $41.17 \le 41.26$, this proves the display above,
  and the excess $E(T)$ is positive until about $T = 186$. For $T \ge 70$ one has $S(T) \ge 0$ and $1.1\,E(T) \le S(T)$. Indeed $S(T) - 1.1\,E(T) = 1.165\,T - 67.636 - 1.6064 \log T$, which is positive at $T = 70$ and increasing for $T \ge 70$, since its derivative $1.165 - 1.6064/T$ is positive there.

  \item \textbf{Comparison of head and tail weights.} Let
  \[
    a = h^2(x-h)^{-1/2} \qquad \text{and} \qquad B = 4(x+h)^{3/2}
  \]
  denote the head weight and tail weight, respectively. Since $35h \le x$ by \eqref{eq:split},
  \[
    B \le 1.1\,a\,T^2.
  \]
  Indeed $a\,T^2 = 4x^2(x-h)^{-1/2}$, so $B/(a\,T^2) = (1 + h/x)^{3/2}(1 - h/x)^{1/2} \le (36/35)^{3/2} < 1.05$ when $h/x \le 1/35$.

  \item \textbf{Combined split bound.} Let $D_i$ denote the second-difference term
  \[
    D_i = \frac{(x+h)^{\rho_i+1} - 2x^{\rho_i+1} + (x-h)^{\rho_i+1}}{\rho_i(\rho_i+1)}
  \]
  for the $i$-th zero. Here $|D_i|$ is the complex modulus, $\rho_i = 1/2 + i\gamma_i$, and the denominator $\rho_i(\rho_i + 1)$ is that of \cite[Lemma~2.2]{Dudek}. Each head term has $|D_i| \le a$, by the integral representation of \cite[p.~774]{Dudek}, and each tail term has $|D_i| \le B/\gamma_i^2$, as in \cite[p.~775]{Dudek}. The head count and the tail bound give
  \[
    \sum_{i} |D_i| \le \left(\frac{T \log T}{\pi} - S(T)\right) a + B\left(\frac{\log T}{\pi T} + \frac{E(T)}{T^2}\right).
  \]
  If $E(T) \ge 0$, then $B E(T)/T^2 \le 1.1\,a\,E(T) \le a\,S(T)$, by $B \le 1.1\,a\,T^2$ and $1.1\,E(T) \le S(T)$. If $E(T) < 0$, then $B E(T)/T^2 < 0 \le a\,S(T)$, since $S(T) \ge 0$. In both cases the excess from the tail sum is absorbed into the slack of the head count, which yields
  \[
    \sum_{i} |D_i| \le \frac{T \log T}{\pi}\,a + \frac{B \log T}{\pi T}.
  \]
  Since $|\Sigma| \le \sum_i |D_i|$, substituting $T = 2x/h$, $a = h^2(x-h)^{-1/2}$, and $B = 4(x+h)^{3/2}$, this upper bound equals the right side of Proposition~\ref{prop:sigma}.
\end{enumerate}
\end{proof}

\section{Completion of the proof}\label{sec:rest}

\begin{lemma}\label{lem:rhs}
For every real $x \ge 65000$, with $h = h(x) = (2/\pi)\sqrt{x}\log x$,
\begin{align*}
  \operatorname{rhs}(x) &= h - \frac{2}{\pi}\left(\frac{x}{\sqrt{x-h}} + \frac{(x+h)^{3/2}}{x}\right)\log\left(\frac{2x}{h}\right) \\
  &\quad - 1.11\sqrt{x+h} - 3(x+h)^{1/3} + 0.98\sqrt{x-h} - \frac{48}{5h} > 0.
\end{align*}
\end{lemma}

\begin{proof}
Set $\delta = \delta(x) = h/x = (2\log x)/(\pi\sqrt{x})$ and $A(\delta) = (1-\delta)^{-1/2} + (1+\delta)^{3/2}$. Since $\frac{d}{dx}((\log x)/\sqrt{x}) = (1 - \frac{1}{2}\log x)x^{-3/2} < 0$ for $x > e^2$, $\delta(x)$ is decreasing for $x \ge 65000$. At $x = 65000$, we have $\sqrt{65000} > 254.95$ (as $254.95^2 = 64999.5025$) and $11 < \log 65000 < 11.1$ (as $e^{11} < 59875 < 65000 < 66171 < e^{11.1}$), so $\delta(x) \le \delta(65000) < (2 \cdot 11.1)/(3.1415 \cdot 254.95) < 0.03$.

For $0 < \delta \le 0.03$, clearly $A(\delta) > 2$. In the other direction, $(1-\delta)(1 + 0.52\delta)^2 = 1 + 0.04\delta - 0.7696\delta^2 - 0.2704\delta^3 \ge 1$ and $(1 + 1.52\delta)^2 - (1+\delta)^3 = 0.04\delta - 0.6896\delta^2 - \delta^3 \ge 0$, so $(1-\delta)^{-1/2} \le 1 + 0.52\delta$ and $(1+\delta)^{3/2} \le 1 + 1.52\delta$, giving $A(\delta) \le 2 + 2.04\delta$.

Dividing $\operatorname{rhs}(x)$ by $\sqrt{x}$ and writing $\log(2/\delta) = \frac{1}{2}\log x + \log\pi - \log\log x$, the first two terms equal
\[
  \frac{2}{\pi}\left(1 - \frac{A(\delta)}{2}\right)\log x + \frac{2}{\pi}A(\delta)(\log\log x - \log\pi).
\]
Since $\log x \ge 11 > \pi$, we have $\log\log x - \log\pi > 0$. Using $A(\delta) > 2$ in the second term and $\frac{1}{2}A(\delta) - 1 \le 1.02\delta$ in the first yields $\operatorname{rhs}(x)/\sqrt{x} \ge F(x)$, where
\begin{align*}
  F(x) &= \frac{4}{\pi}(\log\log x - \log\pi) - \frac{4.08}{\pi^2}\frac{(\log x)^2}{\sqrt{x}} - 1.11\sqrt{1+\delta} \\
  &\quad - \frac{3(1+\delta)^{1/3}}{x^{1/6}} + 0.98\sqrt{1-\delta} - \frac{48}{5h\sqrt{x}}.
\end{align*}
Each term of $F(x)$ is increasing for $x \ge 65000$: $\log\log x - \log\pi$ is increasing; $(\log x)^2/\sqrt{x}$ has derivative $\log x(2 - \frac{1}{2}\log x)x^{-3/2} < 0$ for $x > e^4$; $\delta(x)$ is decreasing while $x^{1/6}$ and $h\sqrt{x} = (2/\pi)x\log x$ are increasing. Thus $F(x) \ge F(65000)$ for all $x \ge 65000$.

At $x = 65000$, we bound each term of $F(65000)$ using $11 < \log 65000 < 11.1$, $\sqrt{65000} > 254.95$, $65000^{1/6} > 6.34$ (as $6.34^3 = 254.840104 < 254.95$), and $\delta(65000) < 0.03$:
\begin{itemize}
  \item $11/\pi > 11/3.1416 > 3.5$ and $\log(3.5) > 1.25$ (as $e^{1.25} < 3.491$), so $\frac{4}{\pi}(\log\log 65000 - \log\pi) > (4/3.1416) \cdot 1.25 > 1.591$;
  \item $\pi^2 > 9.869$, so $\frac{4.08}{\pi^2}\frac{(\log 65000)^2}{\sqrt{65000}} < \frac{4.08 \cdot 11.1^2}{9.869 \cdot 254.95} < 0.200$;
  \item $\sqrt{1.03} < 1.015$, so $1.11\sqrt{1+\delta} < 1.127$;
  \item $1.03^{1/3} < 1.01$ (as $1.01^3 = 1.030301$), so $3(1+\delta)^{1/3}/65000^{1/6} < 3.03/6.34 < 0.478$;
  \item $\sqrt{0.97} > 0.9848$ (as $0.9848^2 = 0.96983104$), so $0.98\sqrt{1-\delta} > 0.965$;
  \item $h(65000) > 0.636 \cdot 254 \cdot 11 > 1700$, so $48/(5h(65000)\sqrt{65000}) < 48/(5 \cdot 1700 \cdot 254) < 0.001$.
\end{itemize}
Combining these bounds gives $F(65000) > 1.591 - 0.200 - 1.127 - 0.478 + 0.965 - 0.001 = 0.750 > 0$, whence $\operatorname{rhs}(x) \ge F(65000)\sqrt{x} > 0$ for every $x \ge 65000$.
\end{proof}

The next lemma is \cite[Lemma~2.1]{Dudek} with a slightly smaller constant and for all $y > 0$, integers included. Its proof is the classical one by contour integration. It does not use the Riemann hypothesis or the value of $\sum_\rho 1/|\rho|^2$.

\begin{lemma}\label{lem:psione}
Let $\psi_1(y) = \sum_{n \le y} (y - n)\Lambda(n)$. For $y > 1$ let $Z(y) = \sum_\rho y^{\rho+1}/(\rho(\rho+1))$, where $\rho$ runs over the nontrivial zeros of the Riemann zeta function with multiplicity, and for $0 < y \le 1$ put $Z(y) = y^2/2 - y\log(2\pi)$. Then for every $y > 0$
\[
  \psi_1(y) = \frac{y^2}{2} - Z(y) - y\log(2\pi) + \varepsilon_1(y), \qquad |\varepsilon_1(y)| \le 2.393.
\]
\end{lemma}

\begin{proof}
For $0 < y \le 1$ we have $\psi_1(y) = 0$, so $\varepsilon_1(y) = 0$ by the choice of $Z$. Let $y > 1$. The series $Z(y)$ converges absolutely, since $\sum_\rho 1/|\rho|^2$ converges. For $n \ge 1$ the integral of $(2\pi i)^{-1} y^{s+1} n^{-s}/(s(s+1))$ over the line $\operatorname{Re} s = 2$ is $\max(y - n, 0)$, so summing over $n$ with weights $\Lambda(n)$, which is allowed by absolute convergence, gives
\[
  \psi_1(y) = \frac{1}{2\pi i}\int_{2 - i\infty}^{2 + i\infty} \Bigl(-\frac{\zeta'}{\zeta}(s)\Bigr)\frac{y^{s+1}}{s(s+1)}\,ds.
\]
Move the line of integration to $\operatorname{Re} s = -U$ with $U \ge 3$ an odd integer. Two estimates of \cite[Chapter~17, p.~108]{Da} are needed. First, there are arbitrarily large $T$ with $\zeta'/\zeta(\sigma \pm iT) = O(\log^2 T)$ uniformly for $-1 \le \sigma \le 2$. Second, $\zeta'/\zeta(s) = O(\log(2|s|))$ for $\operatorname{Re} s \le -1$ outside the circles of radius $1/2$ about the points $-2, -4, \dots$. Since the kernel is $O(y^{\operatorname{Re} s + 1}/|s|^2)$ and $y > 1$, the horizontal segments at height $\pm T$ contribute $O(T^{-2}\log^2 T)$ for fixed $y$, uniformly in $U \le T$, and the line $\operatorname{Re} s = -U$ contributes $O(y^{1-U})$. Let first $T$ and then $U$ tend to infinity. The residues at $s = 1$, at the zeros $\rho$, at $s = 0$, where $\zeta'/\zeta(0) = \log(2\pi)$, at $s = -1$ and at $s = -2r$, $r \ge 1$, give
\[
  \psi_1(y) = \frac{y^2}{2} - Z(y) - y\log(2\pi) + \frac{\zeta'}{\zeta}(-1) - \sum_{r \ge 1}\frac{y^{1-2r}}{2r(2r-1)}.
\]
The logarithmic derivative of the functional equation $\zeta(1-s) = 2(2\pi)^{-s}\cos(\pi s/2)\Gamma(s)\zeta(s)$ at $s = 2$ gives
\[
  \frac{\zeta'}{\zeta}(-1) = \log(2\pi) - 1 + \gamma_0 - \frac{\zeta'}{\zeta}(2),
\]
where $\gamma_0 < 0.5773$ is Euler's constant. Since $0 \le \Lambda(n) \le \log n$ and $(\log t)/t^2$ is decreasing for $t \ge 2$,
\[
  0 < -\frac{\zeta'}{\zeta}(2) = \sum_{n \ge 2}\frac{\Lambda(n)}{n^2} \le \sum_{n=2}^{9}\frac{\log n}{n^2} + \int_9^\infty \frac{\log t}{t^2}\,dt < 0.5956 + 0.3553 < 0.96.
\]
The sum over $r$ lies between $0$ and $\sum_{r \ge 1} 1/(2r(2r-1)) = \log 2$. As $1.837 < \log(2\pi) < 1.838$ and $\gamma_0 > 0.577$, it follows that
\[
  0.7 < 1.837 - 1 + 0.577 - \log 2 < \varepsilon_1(y) < 1.838 - 1 + 0.5773 + 0.96 < 2.376. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\leavevmode
\begin{itemize}
  \item \textbf{The weighted sum.} Let $x \ge 65000$ and $h = h(x)$, so that $x - h > 1$. Lemma 2.2 of \cite{Dudek} follows from Lemma~\ref{lem:psione} by taking the second difference across $x - h, x, x + h$ and dividing by $h$, with $|\varepsilon_2(x,h)| \le 4 \cdot 2.393/h < 48/(5h)$.

  \item \textbf{Primes in the window for $x \ge 65000$.} Let $h = h(x)$. By \eqref{eq:split} the split point $T = 2x/h$ is at least $70$. As $0 \le w \le 1$ and $\Lambda \ge 0$, Lemma 2.2 of \cite{Dudek} and Proposition~\ref{prop:sigma} give
  \[
    \psi(x+h) - \psi(x-h) > h - \frac{2}{\pi}\left(\frac{x}{\sqrt{x-h}} + \frac{(x+h)^{3/2}}{x}\right)\log\left(\frac{2x}{h}\right) - \frac{48}{5h},
  \]
  and subtracting the bound of Proposition~\ref{prop:window} gives $\sum_{x - h < p \le x + h} \log p > \operatorname{rhs}(x)$. By Lemma~\ref{lem:rhs}, $\operatorname{rhs}(x) > 0$ for every real $x \ge 65000$, so there is a prime in $(x - h, x + h]$.

  \item \textbf{Large range.} Let $X \ge 66799$. The map $x \mapsto x + h(x)$ is continuous and increasing, and $65000 + h(65000) \le 66799$, so there is $x \ge 65000$ with $x + h(x) = X$. A prime $p$ in $(x - h(x), x + h(x)]$ satisfies $p \le X$ and $p > X - 2h(x) = X - H(x) \ge X - H(X)$, as $H$ is increasing.

  \item \textbf{Small range.} For every integer $n$ with $2 \le n \le 67000$ there is a prime $p \le n$ with $n - p < g$, where $g$ is the gap of the row of Table~\ref{tab:gaps} that contains $n$; the largest values of $n - p$ in the six rows are $0, 1, 1, 3, 13, 71$. Let $x$ be real with $2 \le x < 67001$, put $n = \lfloor x \rfloor$, and take this prime $p$. Then $p \le n \le x$, and since $n - p \le g - 1$ and $x < n + 1$,
  \[
    x - p < n + 1 - p \le g.
  \]
  If the row of $n$ starts at $t$, then $g \le H(t) \le H(x)$ because $t \le x$ and $H$ is increasing, so $x - H(x) < p \le x$. This uses no Riemann hypothesis.
\end{itemize}

Since $[2, 67001)$ and $[66799, \infty)$ overlap, Theorem~\ref{thm:main} follows.
\end{proof}

\begin{table}[ht]
\centering
\caption{Prime gap data for $2 \le x < 67001$. Each integer $n$ in a row has a prime $p \le n$ with $n - p < g$.}
\label{tab:gaps}
{\small
\begin{tabular}{@{}rrrc@{}}
\toprule
Integers $n$ & Gap $g$ & $H(t)$ at the first $n = t$, about & $g \le H(t)$ \\
\midrule
$2$ & $1$ & $1.25$ & yes \\
$3$ to $4$ & $2$ & $2.42$ & yes \\
$5$ to $6$ & $2$ & $4.58$ & yes \\
$7$ to $22$ & $4$ & $6.56$ & yes \\
$23$ to $199$ & $14$ & $19.15$ & yes \\
$200$ to $67000$ & $72$ & $95.40$ & yes \\
\bottomrule
\end{tabular}
}
\end{table}

For each row of Table~\ref{tab:gaps}, evaluating $H(t) = (4/\pi)\sqrt{t}\log t$ at the left endpoint $t$ gives $H(2) = 1.2481\ldots > 1$, $H(3) = 2.4228\ldots > 2$, $H(5) = 4.5822\ldots > 2$, $H(7) = 6.5551\ldots > 4$, $H(23) = 19.1461\ldots > 14$, and $H(200) = 95.4032\ldots > 72$, confirming $g \le H(t)$ in every row. The largest values of $n - p$ in each row were found by listing the primes up to $67000$ and taking, for each $n$, the distance to the largest prime $p \le n$. To repeat the check, run once through the integers of a row, keep the largest prime seen so far and test that $n - p < g$ at every step; a program doing this for all six rows is the file \path{entries/dudek2014/LeanLab/Dudek2014/SmallRange.lean} of the repository \cite{Repo}.

\subsection*{Cited inputs}

Table \ref{tab:inputs} lists every cited input of the printed proof and of the proof here, with the page of the source that was read.

\begin{table}[ht]
\centering
\caption{Cited inputs: source and page, printed statement, and use.}
\label{tab:inputs}
{\footnotesize
\begin{tabular}{@{}p{0.17\textwidth}p{0.16\textwidth}p{0.36\textwidth}p{0.21\textwidth}@{}}
\toprule
Input & Page & Printed statement & Use \\
\midrule
Theorem 1.1 of \cite{BW} & p.\ 1 & $|N(T) - \frac{T}{2\pi}\log\frac{T}{2\pi e}| \le 0.10076 \log T + 0.24460 \log\log T + 8.08344$ for $T \ge e$ & Used for $T \ge 70$, weakened to \eqref{eq:hsw} \\
Corollary 1.2 of \cite{HSW} & p.\ 221, display 1.5 & The same left side, $\le 0.1038 \log T + 0.2573 \log\log T + 9.3675$ for $T \ge e$; see \cite[p.~2, footnote~1]{BW} & Source of the constants of $R(T)$ \\
Zero count (2.4) of \cite{Dudek}, cited there from \cite{Tr12} & \cite{Dudek}, p.\ 774 & $N(T) < T \log T/(2\pi)$ for $T > 15$, as printed in \cite{Dudek} & Replaced by \eqref{eq:hsw} \\
Corollary 1 of \cite{Tr} & Section 1 & $|N(T) - \frac{T}{2\pi}\log\frac{T}{2\pi e} - \frac{7}{8}| \le 0.112 \log T + 0.278 \log\log T + 2.510 + 0.2/T$ for $T \ge e$, giving $N(T) < T \log T/(2\pi)$ for $T \ge 8.55$ & Later bound, used only to confirm (2.4) of \cite{Dudek} \\
Theorem 14 and (5.5) of \cite{RS} & pp.\ 71, 77; used in \cite{Dudek}, p.\ 775 & $0.98\sqrt{x} < \psi(x) - \theta(x)$ for $x \ge 121$; $\psi(x) - \theta(x) < 1.11\sqrt{x} + 3x^{1/3}$ for $x > 0$ & Replaced by Proposition~\ref{prop:window} \\
Lemma 1 (ii) of \cite{Sk} & p.\ 50; used in \cite{Dudek}, p.\ 775 & $\sum_{\gamma \ge T} 1/\gamma^2 < \log T/(2\pi T)$ for $T \ge \gamma_1$ & Replaced, from \eqref{eq:hsw} \\
Value of $\sum_\rho 1/|\rho|^2$, \cite{Da} & pp.\ 81 to 82; used in \cite{Dudek}, p.\ 773 & $\gamma + 2 - \log 4\pi$ under the Riemann hypothesis & Not used \\
Estimates for $\zeta'/\zeta$, \cite{Da} & Chapter 17, p.\ 108 & $O(\log^2 T)$ on suitable segments $-1 \le \sigma \le 2$ at height $T$; $O(\log(2|s|))$ for $\sigma \le -1$ away from $-2, -4, \dots$ & Used in Lemma~\ref{lem:psione} \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Verification}\label{sec:verif}

The main results of this note are checked in Lean 4 with Mathlib \cite{Mathlib}, version \texttt{v4.35.0-rc3}, in the repository \url{https://github.com/sthubbar/goldbach-lean}, directory \texttt{entries/dudek2014}, commit \texttt{da5cf9edad7896290771dfcab8feee2906399e3d} \cite{Repo}, registered as Palomar entry \texttt{PALOMAR-2026-11-01-000028}, version 1 \cite{Palomar}.

Theorem~\ref{thm:main} is
\begin{center}
{\footnotesize \texttt{LeanLab.PNTPort.ExplicitPsi1.Trivial.theorem2\_of\_RH\_hsw},}
\end{center}
which proves \texttt{PrimeInDudekInterval x} for all real $x \ge 2$, with \texttt{dudekH} the function $H$. It takes two hypotheses, neither declared as an axiom. The first, \texttt{RiemannHypothesis}, is the Riemann hypothesis as stated in Mathlib. A joint statement of the Lean FRO and the Mathlib Initiative dated 21 November 2026 \cite{LeanRH} reports that a library released by L.~Alp\"oge on 20 November 2026 proves this statement, and certifies the statement and the proof as correct. This note neither uses nor checks that library, and its results are stated under the hypothesis. The second, \texttt{HSWN70 gZ}, is \eqref{eq:hsw} for the ordinates of the nontrivial zeros counted with multiplicity, written with main term $M + 7/8$ and remainder $R + 7/8$; its constants are those of Corollary~1.2 of Hasanalizade, Shen and Wong \cite{HSW}, it follows from Theorem~1.1 of Bellotti and Wong \cite{BW}, and it is not proved in Lean; the step from that theorem to \eqref{eq:hsw} is argued by hand in Section~\ref{sec:zeros}. The status of each step is as follows.
\begin{itemize}
  \item Checked in Lean: Lemma~\ref{lem:mass} (\texttt{mass\_le}); Proposition~\ref{prop:window} (\texttt{window\_holds}); Proposition~\ref{prop:sigma} with the real part of $\Sigma$ in place of $\Sigma$, so that the bound for the modulus $|\Sigma|$ is argued by hand (\texttt{sigmaBd\_of\_hsw}); Lemma~\ref{lem:rhs} (\texttt{rhs\_pos}); the bound of Lemma~\ref{lem:psione}, with the real part of $Z$ (\texttt{lemma4\_Zpatch}); and the small range (\texttt{small\_range}, which evaluates Table~\ref{tab:gaps} in the kernel). The real part is all that the proof of Theorem~\ref{thm:main} needs, since the left side of \cite[Lemma~2.2]{Dudek} is real.
  \item Taken as hypotheses: the Riemann hypothesis and the zero count \eqref{eq:hsw}.
  \item Argued by hand only: the step from Theorem~1.1 of \cite{BW} to \eqref{eq:hsw}, and the modulus form of Proposition~\ref{prop:sigma}.
\end{itemize}
Under the same two hypotheses the repository also proves Theorem~1.1 of \cite{Dudek} with $c = 10^8$ and Theorem~1.3 of \cite{Dudek}, as \texttt{theorem1\_of\_RH\_hsw} and \texttt{theorem3\_of\_RH\_hsw}; their proofs are not given in this note.

Code availability. In \texttt{entries/dudek2014}, run \texttt{lake exe cache get}, \texttt{lake build} and \texttt{lake comparator --config=comparator-dudek2014.json}; the comparator checks against \texttt{ChallengeDudek2014.lean}. The axioms used are \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}, with no \texttt{sorry}. Sixteen files under \texttt{LeanLab/PNTPort/StrongPNT} are from \texttt{PrimeNumberTheoremAnd} \cite{PNT}, commit \texttt{c39a751132c88b6e8080b74c74023fd95b3d8be0}, Apache-2.0, credited to its contributors.

\medskip
\noindent
Steve Hubbard designed the research program and directed this work. AI tools, Claude and Gemini, were used to write the Lean code and draft the text. The author takes full responsibility for the content.

\end{document}